\PassOptionsToPackage{expansion=false}{microtype}
\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={A sharp universal profile for multivariate characteristic-function factorization},pdfsubject={Zenodo version DOI: 10.5281/zenodo.24300033},pdfkeywords={characteristic functions, extremal dependence, sharp inequalities, prescribed means, Chebyshev polynomials}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}

\newcommand{\T}{\mathbb T}

\title{A sharp universal profile for multivariate\\ characteristic-function factorization}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{17 November 2026}
\begin{document}
\maketitle
\noindent\small\textbf{DOI:} \href{https://doi.org/10.5281/zenodo.24300033}{10.5281/zenodo.24300033}\normalsize\par\smallskip

\begin{center}
\begin{minipage}{0.93\textwidth}\footnotesize
\textbf{AI assistance disclosure.} AI systems used in the research and manuscript workflow included
\href{https://openai.com/index/gpt-5-6/}{OpenAI GPT-5.6 Sol} and
\href{https://www.anthropic.com/claude-opus-5-5}{Anthropic Claude Opus 5.5}.
They were used for mathematical exploration, proof development and critique, symbolic and numerical verification,
literature search, and manuscript drafting and editing. AI systems are not authors. The author reviewed the
mathematical statements and proofs and takes full responsibility for the content.
\end{minipage}
\end{center}
\medskip

\begin{abstract}
For complex random variables in the closed unit disk, we determine the
largest difference between the mean of their product and the product
of their means when the moduli of those means are prescribed.
Writing these moduli as $\cos\theta_j$, the exact value is
$\prod_j\cos\theta_j-\cos(\min\{\sum_j\theta_j,\pi\})$.
This angle-addition law reduces the universal characteristic-function
factorization problem to a scalar profile
$C(p)=\max_{0\le\theta\le\pi/p}\{\cos^p\theta-\cos(p\theta)\}$.
We prove uniqueness and analytic dependence of its maximizer,
classify all complex extremizers in integer dimension, and give an
analytic proof that $C$ has exactly one inflection point on $(2,\infty)$, lying in $(2,3)$.
In particular, the sharp constants $C_d=C(d)$ form a strictly increasing,
strictly concave sequence tending to $2$.
We also obtain a uniform finite-dimensional approximation, endpoint
asymptotics including a four-term expansion of $C_d$, and a Gamma-law
interpretation of the continuous parameter.
A short real-valued comparison and the arithmetic of rational parameters
complete the description of the profile.
\end{abstract}


\section{The question and the proof mechanism}\label{sec:intro}
For random vectors $X_j\in\mathbb R^{m_j}$, $1\le j\le d$, write
\[
 D_d(X)=\sup_{t_1,\ldots,t_d}
 \left|\varphi_X(t_1,\ldots,t_d)-\prod_{j=1}^d\varphi_{X_j}(t_j)\right|.
\]
Uniqueness of characteristic functions shows that $D_d(X)=0$ precisely
when the blocks are mutually independent. No moment assumptions are
needed. We ask for the sharp upper bound when $d$ is fixed, and for
the distributions that attain it.

Characteristic-function independence tests have a long history
\cite{Csorgo1985}. An early treatment by Kharin and Martinevskii
\cite{MartinevskiiKharin2002} studied stochastic dependence and
uniformity testing through sample characteristic functions.
The present paper concerns the sharp population profile, its equality
cases, and the analysis of the resulting extremal curve.
Classical lower bounds for a single real
characteristic function at integer multiples of a frequency were
studied by Heathcote and Pitman \cite{HeathcotePitman1972}; their
problem differs from prescribing all complex coordinate mean moduli. The uniform Fourier difference for two blocks is
studied directly by Daniu\v{s}is et al.\ \cite{Daniusis2025};
their Theorem~1 and Appendix~A.1 include the bound $1$ obtained from
complex Cauchy--Schwarz. Distance multivariance uses weighted
$L^2$ quantities \cite{BKRS2019}, while kernel criteria compare
embeddings of the joint law and the product of the marginals
\cite{Pfister2018}. These are related ways of observing dependence,
but their statistical questions and norms differ from the sharp
population extremum considered here.

At a fixed frequency, set $Z_j=e^{i\langle t_j,X_j\rangle}$.
It is therefore useful to solve the more general unit-disk problem
\[
 \Delta(Z_1,\ldots,Z_d)
 =\E\prod_j Z_j-\prod_j\E Z_j,\qquad |Z_j|\le1.
\]
Instead of optimizing over all joint laws at once, first prescribe
$r_j=|\E Z_j|$ and write $r_j=\cos\theta_j$.
Cauchy--Schwarz then combines with the cosine addition formula:
the relevant quantity is the total angle $\sum_j\theta_j$.
Below $\pi$, one common random sign attains the bound.
At and above $\pi$, the product can be fixed at $-1$ after
normalizing the means. The sharp profile is proved in
Theorem~\ref{thm:profile}.

Concavity of $\log\cos$ next forces equal angles in the universal
problem. The resulting one-variable maximizer controls the constants,
the equality cases, and the continuous shape of $C(p)$.
Theorem~\ref{thm:inflection} resolves that shape analytically:
there is one change from convexity to concavity, before dimension three.
Our contribution concerns this sharp prescribed-mean geometry,
its extremizers, and the analysis of the resulting scalar curve;
the use of characteristic functions to measure dependence is not new.

Throughout, the means, rather than the full marginal laws, are
prescribed. Fixing the latter is a different feasibility problem.

\section{The exact prescribed-mean profile}\label{sec:profile}
For $r=(r_1,\ldots,r_d)\in[0,1]^d$, define
\[
 \mathcal C_d(r)=
 \sup_{\substack{|Z_j|\le1\\|\E Z_j|=r_j}}
 \left|\Delta(Z_1,\ldots,Z_d)\right|,
 \qquad
 R=\prod_jr_j,\quad \theta_j=\arccos r_j,\quad S=\sum_j\theta_j.
\]
Multiplying coordinates by deterministic unit complex numbers rotates
$\Delta$ without changing its modulus. We may therefore normalize
$\E Z_j=r_j$. A zero mean needs no choice of phase.

\begin{theorem}[Prescribed mean moduli]\label{thm:profile}
For every $d\ge1$,
\[
 \boxed{\mathcal C_d(r)=R-\cos(\min\{S,\pi\}).}
\]
For $S\le\pi$ the value is attained by
$Z_j=e^{i\varepsilon\theta_j}$, where $\varepsilon$ is one fair sign.
For $S\ge\pi$ there is a coupling with these normalized means and
$\prod_jZ_j=-1$ almost surely.
\end{theorem}

The upper bound is an angle-addition argument. Saturation requires a
separate existence argument: a bound of $1+R$ alone does not supply
a coupling with the specified means.

\begin{proof}
We prove the unsaturated upper bound by induction on $d$; for $d=1$
it is zero. Suppose $S=S'+\theta\le\pi$, where $\theta=\theta_d$,
$R'=\prod_{j<d}r_j$, $W=\prod_{j<d}Z_j$, and $u=\E W$.
Put $t=|u-R'|$. Splitting off the last variable gives
\begin{align}
 |\Delta|
 &\le \sqrt{\E|W-u|^2\,\E|Z_d-\cos\theta|^2}
        +\cos\theta\,t \notag\\
 &\le \sin\theta\sqrt{1-|u|^2}+\cos\theta\,t. \label{eq:step}
\end{align}
Induction gives $0\le t\le R'-\cos S'$.
The triangle inequalities give $|u|\ge|R'-t|$: if $t\le R'$,
use $|u|\ge R'-t$; if $t>R'$, use
$t=|u-R'|\le|u|+R'$ and hence $|u|\ge t-R'$.
In particular $R'-t\in[-1,1]$, and we may set
$\phi=\arccos(R'-t)$, so $\phi\le S'$.
Consequently
\[
 |\Delta|\le \sin\theta\sin\phi+
 \cos\theta(R'-\cos\phi)
 =R-\cos(\theta+\phi)\le R-\cos S.
\]
The last step uses $0\le\theta+\phi\le S\le\pi$.
For $S\ge\pi$, the triangle inequality gives $|\Delta|\le1+R$.

For $S\le\pi$, the stated common-sign coupling has the required means
and product mean $\cos S$, so it attains the bound.

It remains to realize saturation. Let
\[
 Q_d=\{r\in[0,1]^d:\textstyle\sum_j\arccos r_j\ge\pi\}.
\]
This is a compact convex set because $\arccos$ is concave on $[0,1]$.
Every point with angle sum exactly $\pi$ has the required coupling
by the common-sign construction.
A cube vertex in $Q_d$ has at least two zero coordinates.
For $k\ge2$ such coordinates, choose independent fair signs
$U_1,\ldots,U_{k-1}$ and set $U_k=-\prod_{j<k}U_j$;
put $1$ in the other coordinates. All required means are correct,
and the product is $-1$.

For completeness, these two types of points generate all of $Q_d$.
If $r\in Q_d$ has angle sum $>\pi$ and a fractional coordinate,
intersect $Q_d$ with the line obtained by varying only that coordinate.
The two endpoints either have that coordinate equal to $0$ or $1$,
or have angle sum $\pi$. Express $r$ as their convex combination and
repeat on endpoints not already of the stated types.
At each continuing step the number of fractional coordinates decreases,
so the construction terminates. Mixing the corresponding couplings
preserves the means and the almost-sure identity for their product.
\end{proof}

For $d=2$ the formula is simply
$\sqrt{1-r_1^2}\sqrt{1-r_2^2}$, the sharp covariance bound.
The angle formulation is what permits the induction to continue
past two coordinates without losing the dependence on the means.

\paragraph{The classical geometry behind the real-part estimate.}
The scalar real-part inequality is an angle-triangle inequality in a
Hilbert space, not an additional claim of priority. For unimodular
$Z_j$ whose means have been rotated to $\E Z_j=r_j\ge0$, let
$U_0=1$ and $U_k=\prod_{j\le k}Z_j$ in complex $L^2$.
All $U_k$ are unit vectors and
$\Re\langle U_{k-1},U_k\rangle=r_k$.
The spherical angle
$\operatorname{ang}(u,v)=\arccos\Re\langle u,v\rangle$
obeys the triangle inequality (see, e.g., \cite{Castano2016});
thus, when $S=\sum_j\arccos r_j\le\pi$,
\begin{equation}\label{eq:spherical-real}
 \Re\E\prod_{j=1}^d Z_j\ge\cos S.
\end{equation}
The genuinely complex question solved by Theorem~\ref{thm:profile}
is the bound on the \emph{modulus of the factorization defect},
not merely this real-part inequality. In particular, the disk
$|\E\prod Z_j-R|\le R-\cos S$ is a \emph{containing disk};
not every point of that disk is asserted to be attainable.

For one random variable the same argument yields a multivariate-
frequency consequence. If $\varphi(t_j)=r_j e^{i\gamma_j}$ and
$\sum_j\arccos r_j\le\pi$, then
\begin{equation}\label{eq:multi-frequency-sphere}
 \Re\left(e^{-i\sum_j\gamma_j}
             \varphi\left(\sum_j t_j\right)\right)
 \ge\cos\left(\sum_j\arccos r_j\right).
\end{equation}
The equal-frequency consequence below is its special case.
This is an implication of classical spherical geometry; arbitrary
frequencies are not claimed to permit simultaneous sharpness.

\paragraph{A one-frequency consequence.}
For a characteristic function $\varphi$ and a fixed $t$ with $\varphi(t)=r e^{i\gamma}$,
$r\ge\cos(\pi/n)$, and integer $n\ge2$, apply
Theorem~\ref{thm:profile} to $n$ copies of the same unit random
variable $e^{itX}$ (without imposing independence). Then
\[
 \operatorname{Re}\bigl(e^{-in\gamma}\varphi(nt)\bigr)
 \ge T_n(r).
\]
The shifted symmetric two-point law $tX=\gamma\pm\arccos r$ modulo $2\pi$ (with equal masses) gives equality. For $n=2$ this is the elementary Jensen bound; for $n=3$ and real characteristic functions it specializes to inequality (18) of Heathcote--Pitman~\cite{HeathcotePitman1972}. For general $n$ it follows directly from Jensen applied to the convex minorant of $T_n$, which agrees with $T_n$ on $[\cos(\pi/n),1]$. We make no priority claim.

\paragraph{A moment-range inclusion, not a range classification.}
The modulus estimate does not determine every attainable complex
product moment. For normalized unimodular variables, set
$s_k=(1-r_k^2)^{1/2}$ and recursively define
\[
 A_1=\{r_1\},\qquad
 A_k=\bigcup_{z\in A_{k-1}}
  \overline D\bigl(r_k z,\,s_k\sqrt{1-|z|^2}\bigr),
\]
where $\overline D(c,\rho)=\{w\in\mathbb C:|w-c|\le\rho\}$.
Writing $W=\prod_{j<k}Z_j$, complex Cauchy--Schwarz gives
\[
 |\E(WZ_k)-r_k\E W|\le
 \sqrt{(1-|\E W|^2)(1-r_k^2)}.
\]
Induction therefore proves $\E\prod_{j=1}^d Z_j\in A_d$.
No reverse inclusion has been proved for $d\ge3$; in particular,
neither exact attainability of every point of $A_d$ nor
order-invariance of this recursion is used elsewhere in the paper.

\section{A unique scalar optimizer}\label{sec:branch}
The equal-angle reduction leads naturally to
\[
 F(p,\theta)=\cos^p\theta-\cos(p\theta),\qquad
 C(p)=\max_{0\le\theta\le\pi/p}F(p,\theta),\quad p>2.
\]
We also set $C(2)=1$. The parameter $p$ is real in this section;
a probabilistic interpretation of its noninteger values is given
in Section~\ref{sec:gamma}.

\begin{theorem}[The continuous branch]\label{thm:continuous}
For every $p>2$, the maximizer $\theta_p$ is unique and nondegenerate.
It satisfies
\begin{equation}\label{eq:stationary}
 \sin(p\theta_p)=\sin\theta_p\cos^{p-1}\theta_p,\qquad
 \frac{\pi}{p+1}<\theta_p<\frac{\pi}{p}.
\end{equation}
Both $\theta_p$ and $C(p)$ are real-analytic. The angle decreases
strictly, while the value increases strictly, with
\begin{equation}\label{eq:Cprime}
 C'(p)=\cos^p\theta_p
 \bigl(\theta_p\tan\theta_p+\log\cos\theta_p\bigr)>0.
\end{equation}
If $\delta_p=\pi-p\theta_p$, then
\[
 0<\delta_p<\min\{\theta_p,\pi/6,\pi/2-\theta_p\}.
\]
\end{theorem}

\begin{proof}
On $(0,\pi/p)$ put
\[
 q_p(\theta)=\frac{\sin(p\theta)}
                  {\sin\theta\cos^{p-1}\theta}.
\]
The derivative $F_\theta$ has the sign of $q_p-1$.
The ratio decreases from $p$ to $0$: indeed its logarithmic derivative
has the sign of
\[
 (p-1)\sin\theta\cos((p-1)\theta)
 -\cos\theta\sin((p-1)\theta).
\]
There is no need to distinguish the signs of the cosines. For
$0<b<a$, the sine-comparison numerator
\[
 W_{a,b}(t)=a\sin(bt)\cos(at)-b\cos(bt)\sin(at)
\]
satisfies $W_{a,b}(0)=0$ and
\[
 W'_{a,b}(t)=-(a^2-b^2)\sin(at)\sin(bt)<0,
 \qquad 0<t<\pi/a.
\]
Apply this with $a=p-1$, $b=1$ and $t=\theta<\pi/p$.
Thus $q_p=1$ has exactly one root and
$F_{\theta\theta}(p,\theta_p)<0$.
We also record the classical comparison used below:
$\tan t/t$ is strictly increasing on $(0,\pi/2)$, since its derivative
has numerator $t-\sin t\cos t>0$.

Set $\delta=\pi-p\theta_p$.
Stationarity gives $\sin\delta<\sin\theta_p$, while
$0<\delta<\pi-\theta_p$. Hence $\delta<\theta_p$, proving the lower
bound on $\theta_p$. In particular $\delta<\pi/2$.
Since
\[
 \sin\delta=\sin\theta_p\cos^{p-1}\theta_p
 <\sin\theta_p\cos\theta_p\le\tfrac12
 \quad\hbox{and}\quad
 \sin\delta<\cos\theta_p,
\]
the remaining bounds follow.

The analytic implicit-function theorem applies to
$H(p,\theta)=\sin(p\theta)-\sin\theta\cos^{p-1}\theta$.
At its root $H_\theta=F_{\theta\theta}/p<0$.
Writing $L=-\log\cos\theta$, we have
\[
 H_p=-\theta\cos\delta+L\sin\delta<0,
\]
because $L\sin\delta\le L\sin\theta\cos\theta
\le\sin\theta/e<\theta/e<\theta\cos\delta$.
Here the sharp inequality $-c\log c\le1/e$ holds for every $c>0$,
with equality only at $c=e^{-1}$, as follows by differentiation; and
$\delta<\pi/6$ implies $\cos\delta>\sqrt3/2>1/e$.
Thus $\theta_p'=-H_p/H_\theta<0$.
Differentiating the value at the stationary point gives
\eqref{eq:Cprime}; its bracket is positive since its derivative
with respect to $\theta$ is $\theta\sec^2\theta$ and it vanishes at zero.
\end{proof}

\section{Sharp constants and all extremizers}\label{sec:constants}
The scalar analysis now gives the universal answer. The classification
of equality is stated separately: coordinatewise two-point support
does not by itself imply that the signs of different coordinates agree.

\begin{theorem}[Universal constant]\label{thm:Cd}
For every integer $d\ge2$,
\[
 \boxed{
 \sup_{|Z_j|\le1}|\Delta(Z_1,\ldots,Z_d)|
 =C_d:=C(d)
 =\|T_d-x^d\|_{L^\infty[-1,1]}.
 }
\]
In particular $D_d(X)\le C_d$ for arbitrary random blocks, and this
bound is attained already by identical real fair signs at a suitable
common frequency. Moreover $C_d$ increases strictly to $2$.
\end{theorem}
\begin{proof}
On $S\le\pi$, concavity of $\log\cos$ gives
$\prod_j\cos\theta_j\le\cos^d(S/d)$, by continuity also at zero
factors. On $S\ge\pi$, the same inequality bounds the profile by
$1+\cos^d(\pi/d)$, the endpoint of the scalar problem.
Theorem~\ref{thm:profile} therefore gives the first equality.
The construction $Z_j=e^{i\varepsilon\theta}$ attains every scalar
value and is obtained from $X_j=\varepsilon$ at frequency $\theta$.
In particular, when $d\ge3$ the unique interior maximizer
$\theta_d<\pi/d$ gives the strict scalar separation
$C_d>1+\cos^d(\pi/d)$ used below and in companion stability results.

To justify the norm on the whole interval, use
$T_d(\cos\theta)=\cos(d\theta)$ \cite[18.5.1--18.5.2]{DLMF}
and parity to reduce to $\theta\in[0,\pi/2]$.
For $\theta\ge\pi/d$,
$F(d,\theta)\le1+\cos^d(\pi/d)<C_d$ if $d\ge3$.
Whenever $F(d,\theta)<0$, its absolute value is at most $1<C_d$.
Thus no later oscillation contributes a maximizer.
The case $d=2$ follows from $T_2(x)-x^2=x^2-1$.
Strict growth has the following direct quantitative proof. For $d\ge3$,
let $\alpha$ be any maximizer of $F(d,\cdot)$ on $[0,\pi/d]$.
Replace one of its $d$ angles by two angles $\alpha/2$.
The total angle is unchanged; Theorem~\ref{thm:profile} in dimension
$d+1$ therefore gives
\[
 C_{d+1}-C_d\ge
 \cos^{d-1}\alpha\bigl(\cos^2(\alpha/2)-\cos\alpha\bigr)
 =\cos^{d-1}\alpha\sin^2(\alpha/2)>0.
\]
Indeed $\alpha>0$ and $\alpha\le\pi/d<\pi/2$.
For $d=2$, the value at $\cos\theta=1/\sqrt3$ in dimension three is
$2/\sqrt3>1=C_2$. This proof does not need uniqueness of $\alpha$
or differentiability in dimension.
Finally $1+\cos^d(\pi/d)\le C_d\le2$, and the lower bound tends to $2$.
\end{proof}

\begin{corollary}[Critical polynomial]\label{cor:critical}
For $d\ge3$, write $c_d=\cos\theta_d$. Then
\[
 U_{d-1}(c_d)=c_d^{d-1},\qquad C_d=U_{d-2}(c_d).
\]
The maximizers of $|T_d(x)-x^d|$ are exactly $\pm c_d$.
Equivalently, $\tan^2\theta_d$ is the root selected by
$\pi/(d+1)<\theta_d<\pi/d$ of
\[
 A_d(x)=\sum_{j=0}^{\lfloor(d-1)/2\rfloor}
                 (-1)^j\binom d{2j+1}x^j-1.
\]
In particular
\[
 C_2=1,\qquad C_3=\frac2{\sqrt3},\qquad C_4=\frac97.
\]
\end{corollary}
\begin{proof}
Use $U_{d-1}(\cos\theta)=\sin(d\theta)/\sin\theta$
in \eqref{eq:stationary}, followed by
$T_d(x)=xU_{d-1}(x)-U_{d-2}(x)$.
Dividing the imaginary part of $(\cos\theta+i\sin\theta)^d$
by $\sin\theta\cos^{d-1}\theta$ gives $A_d(\tan^2\theta)=0$.
The norm argument in the previous proof and uniqueness of $\theta_d$
give the asserted maximizers.
For $d=3,4$ the stationary equations give respectively
$c_d^2=1/3,4/7$, and substitution yields the displayed values.
\end{proof}

\paragraph{A three-moment rigidity calculation.}
The equality argument below can be checked without separately tracking
all equality cases of complex Cauchy--Schwarz. Suppose $|W|,|Z|\le1$,
$0<\vartheta<\pi/2$, $0<\sigma$, $\sigma+\vartheta<\pi$, and
\[
 \E W=\cos\sigma,
 \qquad \E Z=\cos\vartheta,
 \qquad \E(WZ)=\cos(\sigma+\vartheta).
\]
Write $a=\sin\vartheta$, $b=\sin\sigma$ and
$c=\sin(\sigma+\vartheta)=a\cos\sigma+b\cos\vartheta$.
The nonnegative random variable
\[
 \mathcal R=|aW+b\overline Z-c|^2
              +a^2(1-|W|^2)+b^2(1-|Z|^2)
\]
has expectation
\[
 a^2+b^2+c^2+2ab\cos(\sigma+\vartheta)
 -2ac\cos\sigma-2bc\cos\vartheta=0.
\]
Thus $|W|=|Z|=1$ and $aW+b\overline Z=c$ almost surely.
Since $a,b,c>0$, taking the squared modulus yields
$\Re Z=\cos\vartheta$. Consequently
$Z=e^{i\varepsilon\vartheta}$ and $W=e^{i\varepsilon\sigma}$
for one sign; the real mean of $Z$ makes it fair.
The crucial input is the three \emph{exact} moments, including the phase
of $\E(WZ)$; they must first be obtained from saturation.

\begin{theorem}[Equality and a common sign]\label{thm:equality}
Let $d\ge3$. Equality $|\Delta|=C_d$ holds exactly when
\[
 Z_j=a_j e^{i\varepsilon\theta_d}\quad\hbox{almost surely},\qquad
 a_j\in\T,
\]
for one common fair sign $\varepsilon$ and deterministic phases $a_j$.
For $d=2$, equality holds exactly when both variables are unimodular,
have mean zero, and $Z_1Z_2$ is a constant of modulus one.
\end{theorem}
\begin{proof}
For $d\ge3$, the scalar maximum is strictly larger than the saturated
endpoint and than $1$. Equality therefore forces $S<\pi$, no zero
means, and equality in strict concavity of $\log\cos$:
all mean angles equal $\theta=\theta_d$.
Normalize all means to $c=\cos\theta$.

Fix $Z=Z_k$ and write $W=\prod_{j\ne k}Z_j$,
$u=\E W$, $S'=(d-1)\theta$, $R'=c^{d-1}$ and $t=|u-R'|$.
All bounds in the proof of \eqref{eq:step} are saturated.
The strict angular comparison gives $t=R'-\cos S'$, and the preceding
square-root comparison gives $|u|=|\cos S'|$.
Writing $q=\cos S'$, the two squared-distance identities
\[
 |u|^2=q^2,\qquad |u-R'|^2=(R'-q)^2
\]
give $\Re u=q$ because $R'>0$, and hence $u=q$.
This calculation is valid even when $q<0$.
Moreover $t>0$: there are at least two strictly positive angles
in $S'$, and their cosine product exceeds $\cos S'$.

Put $A=\E[(W-u)(Z-c)]$ and $B=c(u-R')=-ct<0$.
Equality in the total triangle inequality forces $A$ to point in the
same negative real direction as $B$; its modulus is
$\sin\theta\sin S'$. Thus
$\E(WZ)=c\cos S'-\sin\theta\sin S'=\cos(d\theta)$.
The three-moment calculation now applies and gives $|W|=|Z|=1$ and
\begin{equation}\label{eq:equalityaffine}
 W=\frac{\sin(d\theta)}{\sin\theta}
       -\frac{\sin S'}{\sin\theta}\overline Z.
\end{equation}
Consequently $Z_k=e^{i\varepsilon_k\theta}$,
$W=e^{i\varepsilon_kS'}$ and
$\prod_jZ_j=e^{i\varepsilon_k d\theta}$.
Since $0<d\theta<\pi$, the two product values are distinct.
The signs therefore coincide almost surely for every coordinate;
the real means make this common sign fair. The converse is immediate.

For $d=2$, the bound
$|\Delta|^2\le(1-|\E Z_1|^2)(1-|\E Z_2|^2)\le1$
forces both means to vanish and both moduli to equal one almost surely.
Equality in complex Cauchy--Schwarz then means
$Z_2=a\overline Z_1$, $|a|=1$, exactly as stated.
\end{proof}

\begin{proposition}[Equality at prescribed unequal means]
\label{prop:unequal-equality}
Let $d\ge3$, let $0<r_j<1$, set $\theta_j=\arccos r_j$,
and assume $S=\sum_j\theta_j<\pi$. For complex variables
$|Z_j|\le1$ normalized by $\E Z_j=r_j$, equality in
Theorem~\ref{thm:profile}, i.e.
\[
 \left|\E\prod_j Z_j-\prod_jr_j\right|
       =\prod_jr_j-\cos S,
\]
holds if and only if
\[
 Z_j=e^{i\varepsilon\theta_j}\quad(1\le j\le d)
\]
for one common fair sign $\varepsilon\in\{-1,+1\}$.
With arbitrary nonzero complex means, deterministic coordinate
rotations give the corresponding equality family.
\end{proposition}
\begin{proof}
The common-sign coupling proves sufficiency. For necessity, fix $k$
and set $W=\prod_{j\ne k}Z_j$, $u=\E W$,
$R'=\prod_{j\ne k}r_j$, $S'=S-\theta_k$ and $t=|u-R'|$.
Apply the proof of \eqref{eq:step} with this coordinate last.
Strict angular comparison and saturation give
\[
 t=R'-\cos S',\qquad |u|=|\cos S'|.
\]
The same two-distance subtraction as in Theorem~\ref{thm:equality}
gives $u=\cos S'$, without a sign restriction on $\cos S'$.
Also $t>0$ because the remaining $d-1\ge2$ angles are positive.
Thus $B=r_k(u-R')<0$, and equality in the triangle inequality for
$\E[(W-u)(Z_k-r_k)]+B$ fixes the negative covariance direction.
Its modulus is $\sin\theta_k\sin S'$, so
\[
 \E(WZ_k)=\cos S,\qquad
 W=\frac{\sin S}{\sin\theta_k}
       -\frac{\sin S'}{\sin\theta_k}\overline{Z_k},
 \qquad |W|=|Z_k|=1
\]
by the three-moment calculation. It follows that
$Z_k=e^{i\varepsilon_k\theta_k}$ and
$\prod_jZ_j=e^{i\varepsilon_kS}$.
Because $0<S<\pi$, all these signs agree almost surely;
$\E Z_k=r_k$ makes the sign fair.
\end{proof}

\paragraph{Why at least three nontrivial coordinates matter.}
For two coordinates, equality in complex covariance can permit
opposite signs. When one of the remaining $r_j$ is $1$, that
coordinate is deterministic and should be removed before applying
the classification; the proposition asserts its conclusion only for
strictly interior mean moduli.

\section{The shape of the continuous profile}\label{sec:curvature}
The envelope formula determines curvature, but its two terms have
opposite signs. A change of variables isolates the sign in one scalar
quantity. The only range split will be at $p=3$, where the optimizer
is explicit:
\[
 \theta_3=\arctan\sqrt2,\qquad
 \sin\theta_3=\sqrt{2/3},\qquad \cos\theta_3=1/\sqrt3.
\]

For this section write, at $\theta=\theta_p$,
\[
 s=\sin\theta,\quad c=\cos\theta,\quad T=\tan\theta,\quad
 L=-\log c,\quad b=L/\theta,\quad y=s-bc,\quad
 \delta=\pi-p\theta.
\]
The functions
\[
 h(\theta)=y/\theta,\qquad U(\theta)=\theta h(\theta)^2,
 \qquad V(\theta)=\frac{L^2}{\theta^2\tan\theta}
\]
will be used before restricting to the stationary branch.

\begin{lemma}[Two angular estimates]\label{lem:angular}
For $0<\theta<\pi/2$,
\[
 h>\tfrac12,\quad h'>0,\quad U'>\tfrac14,\qquad
 V<\tfrac{\theta}{4},\quad b\le T/2.
\]
\end{lemma}
\begin{proof}
Let $a(\theta)=\theta\sin\theta-\cos\theta\,L=\theta^2h(\theta)$.
It satisfies $a(0)=a'(0)=0$, $a''(0)=1$, and
\[
 a'''=\sin\theta(T^2-L)+\cos\theta(T-\theta)>0.
\]
Indeed, $T>\theta$, and $(T^2-L)'=T(1+2T^2)>0$.
Thus
\[
 h(\theta)=\int_0^1(1-t)a''(t\theta)\,dt>\tfrac12,\qquad h'>0,
\]
and $U'=h^2+2\theta hh'>1/4$.
Convexity of $\tan$ gives
$L=\int_0^\theta\tan t\,dt\le\theta T/2$.

To control $V$, set $Q=\theta T-4b^2$ and define
\[
 \rho(\theta)=\sin\theta-\theta\cos\theta,\qquad
 J(\theta)=\theta^2+\theta\sin\theta\cos\theta-2\sin^2\theta.
\]
Since $\rho(0)=0$ and $\rho'=\theta\sin\theta>0$, one has $\rho>0$.
Moreover $J(0)=J'(0)=0$ and
$J''=4\sin\theta\,\rho>0$, so $J>0$.
Using $b'=(T-b)/\theta$ and $(2b-T)^2\ge0$ gives
\[
 Q'=T+\theta\sec^2\theta-\frac{8b(T-b)}\theta
 \ge T+\theta\sec^2\theta-\frac{2T^2}\theta
 =\frac{J}{\theta\cos^2\theta}>0.
\]
Finally $L(0)=L'(0)=0$ implies $b\to0$ and $Q\to0$ as
$\theta\downarrow0$. Thus $Q>0$, or
$V=b^2/T<\theta/4$, on the full asserted interval.
\end{proof}

\begin{proposition}[A scalar curvature test]\label{prop:curvature}
Define
\[
 \Psi(p)=(\pi-\delta)U(\theta)+\tan\delta\,V(\theta)
        =py^2+\frac{c^p}{\cos\delta}\,b^2.
\]
Then
\begin{equation}\label{eq:curvature}
 C''(p)=\frac{c^p\cos\delta\,\theta^2}{c^2 D}\,[\Psi(p)-1],
 \qquad
 D=p\cos\delta+c^p-(p-1)c^pT^2>0.
\end{equation}
In particular, $C''(p)$ and $\Psi(p)-1$ have the same sign.
\end{proposition}
\begin{proof}
Differentiating the stationary value gives
\[
 C''=F_{pp}+\frac{F_{p\theta}^2}{-F_{\theta\theta}}.
\]
At the stationary point,
\[
 F_{pp}=c^pL^2-\theta^2\cos\delta,\qquad
 F_{p\theta}=p(c^pTL-\theta\cos\delta),\qquad
 -F_{\theta\theta}=pD.
\]
The last quantity is positive by Theorem~\ref{thm:continuous}.
Substitution and $\sin\delta=sc^{p-1}$ give
\eqref{eq:curvature}. The alternative expression for $\Psi$
uses $\tan\delta\,\cot\theta=c^p/\cos\delta$.
\end{proof}

\begin{theorem}[Exactly one inflection for $p>2$]\label{thm:inflection}
On the interval $(2,\infty)$ there is exactly one $p_0\in(2,3)$
such that $C''(p_0)=0$.
Moreover,
\[
 C''(p)>0\quad(2<p<p_0),\qquad
 C''(p)<0\quad(p>p_0).
\]
\end{theorem}
\begin{proof}
We first exclude the whole range $p\ge3$.
By monotonicity, $\theta\le\theta_3<1$ and $\theta_3<\pi/3$.
For $\theta_3<1$, the elementary Taylor bound
$\cos1<1-\frac12+\frac1{24}=13/24<1/\sqrt3$ suffices.
Lemma~\ref{lem:angular} therefore gives
\[
 py^2=p\theta^2h(\theta)^2<\pi h(\pi/3)^2.
\]
Now
\[
 h(\pi/3)=\frac{3\sqrt3}{2\pi}-\frac{9\log2}{2\pi^2}
 <\frac{3\sqrt3}{2\pi}-\frac3{\pi^2}.
\]
Here $\log2>2/3$ follows by integrating the strictly convex function
$1/t$ on $[1,2]$ and comparing it with its midpoint value.
With $x=2/(\sqrt3\pi)\in(0,1)$, the last square satisfies
\[
 \pi h(\pi/3)^2
 <\frac{27\sqrt3}{8}x(1-x)^2
 \le\frac{\sqrt3}{2},
\]
using the elementary maximum $x(1-x)^2\le4/27$ on $[0,1]$.
The other part of $\Psi$ obeys
\[
 \frac{c^p}{\cos\delta}b^2
 \le \frac{c^{p-2}s^2}{2\sqrt3}
 \le \frac{c(1-c^2)}{2\sqrt3}\le\frac19.
\]
The last maximum is attained at $c=1/\sqrt3$.
Thus
\begin{equation}\label{eq:uppercurvature}
 \Psi(p)<\frac{\sqrt3}{2}+\frac19<1,\qquad p\ge3.
\end{equation}

It remains to show a single crossing on $(2,3)$.
Here $\theta>\theta_3>\pi/4$, so $sc\le\sqrt2/3$.
Since $\sin\delta<sc$, we obtain
\begin{equation}\label{eq:deltabounds}
 \frac{\tan\delta}{sc}\le\frac3{\sqrt7},
 \qquad \tan^2\delta\le\frac27.
\end{equation}
Regard $\delta$ as a function of $\theta$ along the stationary branch,
and let a dot denote this derivative. Logarithmic differentiation of
$\sin\delta=sc^{p-1}$, with $p=(\pi-\delta)/\theta$, gives
\[
 \dot\delta=\frac{1-psy}{sc(\cot\delta-b)}.
\]
The denominator is positive because
$H_p=-\theta\cos\delta+L\sin\delta<0$ in the proof of
Theorem~\ref{thm:continuous}, equivalently $b\tan\delta<1$.
The numerator is negative because
\[
 psy=(\pi-\delta)s h
 >\frac{5\pi}{6}\frac45\frac12=\frac\pi3>1.
\]
Finally $p'(\theta)=-(p+\dot\delta)/\theta<0$, so
\[
 -p<\dot\delta<0.
\]

Differentiating $V=b^2c/s$ gives
\[
 sc\,V'=\frac{2b(T-b)c^2}{\theta}-V\ge -V.
\]
Consequently, by Lemma~\ref{lem:angular} and \eqref{eq:deltabounds},
\[
 \tan\delta\,V'>-\frac{3\theta}{4\sqrt7},\qquad
 \sec^2\delta\,V-U<\frac{\theta}{4}\tan^2\delta
 \le\frac{\theta}{14}.
\]
Combining these inequalities, without splitting at another angle,
yields
\begin{align*}
 \frac{d\Psi}{d\theta}
 &=(\pi-\delta)U'+\tan\delta\,V'
       +\dot\delta(\sec^2\delta\,V-U)\\
 &>\frac{\pi-\delta}{4}-\frac{3\theta}{4\sqrt7}
       -\frac{p\theta}{14}\\
 &=\frac5{28}(\pi-\delta)-\frac{3\theta}{4\sqrt7}\\
 &>\pi\left(\frac{25}{168}-\frac3{8\sqrt7}\right)>0.
\end{align*}
The final sign is the elementary inequality $25\sqrt7>63$.
Since $\theta_p$ decreases, $\Psi(p)$ decreases strictly on $(2,3)$.

For the lower-end limit put $x=\pi/2-\theta_p$ and
$\varepsilon=p-2$. The already proved inequalities $0<\delta_p<x$
and the identity $\delta_p=px-\pi\varepsilon/2$ give directly
\[
 \frac{\pi\varepsilon}{2p}<x<
 \frac{\pi\varepsilon}{2(p-1)}.
\]
Hence $\theta_p\to\pi/2$ as $p\downarrow2$.
Now $c\log c\to0$, $y\to1$, and
$0\le c^pL^2\le c^2L^2\to0$, so $\Psi(p)\to2$.
Together with \eqref{eq:uppercurvature}, this proves exactly one
crossing. Formula~\eqref{eq:curvature} supplies the asserted signs.
\end{proof}

The cutoff $3$ is dictated by the explicit optimizer $\theta_3$,
not by a decimal estimate of the inflection point.
The intermediate constants in the proof are only bounds for
angular quantities; they are not additional sharp constants of the theory.

\begin{corollary}[Strict discrete concavity]\label{cor:discrete}
For all integers $d\ge2$,
\[
 C_{d+2}-2C_{d+1}+C_d<0.
\]
\end{corollary}
\begin{proof}
For $d\ge3$, the mean value theorem gives points
$\xi_0\in(d,d+1)$ and $\xi_1\in(d+1,d+2)$ with
\[
 C_{d+1}-C_d=C'(\xi_0),\qquad
 C_{d+2}-C_{d+1}=C'(\xi_1).
\]
Since $C''<0$ on $[3,\infty)$, its derivative is strictly decreasing
there, and $\xi_0<\xi_1$ proves the result.
The remaining case is exact:
\[
 C_4-2C_3+C_2=\frac{16}{7}-\frac4{\sqrt3}<0,
\]
since $48<49$.
\end{proof}

\section{A finite-dimensional approximation and the two endpoints}
\label{sec:asymptotics}
The lower endpoint $\pi/(d+1)$ of the optimizer interval is a
particularly useful trial point. At that point the two angles
$d\theta$ and $\pi-\theta$ coincide. The next proposition measures
the price of using it instead of the true optimizer.

\begin{proposition}[A uniform approximation]\label{prop:uniform}
For $d\ge4$, put
\[
 \alpha_d=\frac{\pi}{d+1},\qquad
 \widetilde C_d=\cos\alpha_d+\cos^d\alpha_d,\qquad
 \delta_d=\pi-d\theta_d.
\]
Then
\[
 0<C_d-\widetilde C_d\le\frac{\pi^6}{4d^4},
 \qquad
 0<\alpha_d-\delta_d\le\frac{\pi^3}{2d^2}.
\]
\end{proposition}
\begin{proof}
On $[\alpha_d,\pi/d]$, write $\delta=\pi-d\theta$.
Since $d\ge4$, $\theta\le\pi/4$, $\delta\le\alpha_d$, and
\[
 -\frac{F_{\theta\theta}}d
 =d\cos\delta+\cos^d\theta
       -(d-1)\sin^2\theta\cos^{d-2}\theta
 \ge d\cos\alpha_d-\frac{d-1}{4}>\frac d2.
\]
We used $\cos\alpha_d\ge\cos(\pi/5)>3/4$.
At the trial point,
\[
 0<F_\theta(d,\alpha_d)
 =d\sin\alpha_d(1-\cos^{d-1}\alpha_d)
 \le\frac{d(d-1)\alpha_d^3}{2}<\frac{\pi^3}{2d}.
\]
The inequality $1-c^{d-1}\le(d-1)(1-c)$ is the finite geometric sum.
A twice differentiable function with second derivative at most
$-d^2/2$ lies below its tangent minus $d^2(\theta-\alpha_d)^2/4$.
Maximizing this quadratic gives
\[
 C_d-F(d,\alpha_d)
 \le\frac{F_\theta(d,\alpha_d)^2}{d^2}
 <\frac{\pi^6}{4d^4}.
\]

For the angle estimate, stationarity implies
\[
 \sin\theta_d-\sin\delta_d
 =\sin\theta_d(1-\cos^{d-1}\theta_d)
 \le\frac{(d-1)\theta_d^3}{2}.
\]
The left side is at least
$\cos\theta_d(\theta_d-\delta_d)$.
As $\alpha_d-\delta_d=\frac{d}{d+1}(\theta_d-\delta_d)$,
\[
 \alpha_d-\delta_d
 \le\frac{\pi^3}{2d^2}
       \frac{d-1}{(d+1)\cos(\pi/d)}
 \le\frac{\pi^3}{2d^2}.
\]
For the last step,
$\cos(\pi/d)\ge1-\pi^2/(2d^2)\ge(d-1)/(d+1)$ for $d\ge4$.
For instance, $\pi^2<10$ reduces this to $2d^2\ge5(d+1)$.
\end{proof}

\begin{proposition}[Endpoint expansions]\label{prop:asymptotics}
As $p\to\infty$, with $\alpha=\pi/(p+1)$,
\begin{align*}
 \theta_p&=\alpha+\frac{\pi^3}{2p^3}+O(p^{-4}),\\
 C(p)&=\cos\alpha+\cos^p\alpha+\frac{\pi^6}{8p^4}+O(p^{-5})
       =2-\frac{\pi^2}{2p}+O(p^{-2}).
\end{align*}
As $\varepsilon\downarrow0$,
\begin{align}
 C(2+\varepsilon)
 &=1+\frac{\pi^2}{8}\varepsilon^2
   +\frac{\pi^2}{4}\varepsilon^3
       \bigl(\log\varepsilon+\log(\pi/2)-1\bigr)
   +O(\varepsilon^4\log^2\varepsilon),\label{eq:smallp}\\
 C'(2+\varepsilon)
 &=\frac{\pi^2}{4}\varepsilon+
   O(\varepsilon^2|\log\varepsilon|).\label{eq:smallpprime}
\end{align}
Thus the extension $C(p)=1$ for $1<p\le2$ is $C^1$, but not $C^2$,
at $p=2$.
\end{proposition}
\begin{proof}
For large $p$, the optimizer interval
$[\alpha,\pi/p]$ has length $O(p^{-2})$.
Uniformly on it,
\[
 F_{\theta\theta}=-p^2+O(p),\qquad
 F_\theta(p,\alpha)=\frac{\pi^3}{2p}+O(p^{-2}).
\]
The mean value theorem first gives
$\theta_p-\alpha=O(p^{-3})$ and then the displayed angle expansion.
Taylor's formula between $\alpha$ and $\theta_p$ gives
\[
 F(p,\theta_p)-F(p,\alpha)
 =\frac{\pi^6}{8p^4}+O(p^{-5}).
\]
The asserted uniform bounds follow directly from
$\theta=O(p^{-1})$, $\pi-p\theta=O(p^{-1})$,
$\sin t=t+O(t^3)$, and $\log\cos t=-t^2/2+O(t^4)$.
Expanding the trial value gives the remaining leading term.

At the lower endpoint we localize the optimizer before expanding.
Put $p=2+\varepsilon$ and $x=\pi/2-\theta_p$.
The bounds $0<\delta_p<x$ and
$\delta_p=px-\pi\varepsilon/2$ imply
\begin{equation}\label{eq:localization}
 \frac{\pi}{2p}<\frac{x}{\varepsilon}
             <\frac{\pi}{2(p-1)}.
\end{equation}
Hence $u=x/\varepsilon$ stays in a fixed compact subset of $(0,\infty)$.
Uniform expansion of
$\sin\delta_p=\cos x\,\sin^{1+\varepsilon}x$ now gives
\[
 \frac{\delta_p}{x}
 =1+\varepsilon\log x+O(\varepsilon^2\log^2\varepsilon+x^2).
\]
Since $\delta_p/x=p-\pi/(2u)$, it follows that
\[
 u=\frac{\pi}{2}+O(\varepsilon|\log\varepsilon|).
\]
This is the needed optimizer scale, obtained from stationarity.

For $\theta=\pi/2-\varepsilon u$, uniformly in that compact interval,
\begin{align*}
 F(2+\varepsilon,\theta)
 ={}&1+\varepsilon^2
       \left[u^2-\tfrac12(2u-\pi/2)^2\right]\\
 &+\varepsilon^3
       \left[u^2\log(\varepsilon u)-u(2u-\pi/2)\right]
       +O(\varepsilon^4\log^2\varepsilon).
\end{align*}
The quadratic bracket is maximized at $u=\pi/2$.
Inserting the proved localization changes the value only by
$O(\varepsilon^4\log^2\varepsilon)$ and gives \eqref{eq:smallp}.
Finally insert the same localization into the exact formula
\eqref{eq:Cprime} to get \eqref{eq:smallpprime};
no asymptotic remainder has been differentiated.
The latter formula proves both the $C^1$ extension and its failure
to be $C^2$ across the constant branch.
\end{proof}

\begin{corollary}[Four-term expansion]\label{cor:asymp}
As $d\to\infty$, the sharp constants have the expansion
\begin{equation}\label{eq:four-term}
\begin{aligned}
C_d={}&2-\frac{\pi^2}{2d}
+\frac{\pi^2(\pi^2+4)}{8d^2}\\
&-\frac{\pi^2(\pi^4+28\pi^2+24)}{48d^3}\\
&+\frac{\pi^2(\pi^6+112\pi^4+624\pi^2+192)}{384d^4}
+O(d^{-5}).
\end{aligned}
\end{equation}
Consequently,
\begin{equation}\label{eq:increment-asymptotic}
C_{d+1}-C_d
=\frac{\pi^2}{2d^2}
 -\frac{\pi^2(\pi^2+6)}{4d^3}+O(d^{-4}).
\end{equation}
\end{corollary}
\begin{proof}
The first-order asymptotic in Proposition~\ref{prop:asymptotics}
conceals the higher-order terms needed for the increment formula.
They follow from the same approximating point, with no new
optimization argument. Put $u=d^{-1}$ and
$\alpha_d=\pi u/(1+u)$. Taylor's formula at zero gives
\begin{align*}
\cos\alpha_d
={}&1-\frac{\pi^2}{2}u^2+\pi^2u^3
 +\left(\frac{\pi^4}{24}-\frac{3\pi^2}{2}\right)u^4+O(u^5),\\
d\log\cos\alpha_d
={}&-\frac{\pi^2}{2}u+\pi^2u^2
 -\left(\frac{3\pi^2}{2}+\frac{\pi^4}{12}\right)u^3
 +\left(2\pi^2+\frac{\pi^4}{3}\right)u^4+O(u^5).
\end{align*}
Exponentiate the second expansion, add the first, and use
\[
 C_d=\cos\alpha_d+\cos^d\alpha_d
      +\frac{\pi^6}{8}u^4+O(u^5),
\]
proved in Proposition~\ref{prop:asymptotics}.
Collecting powers of $u$ gives~\eqref{eq:four-term}.
Replacing $d$ by $d+1$ and subtracting the two expansions
proves~\eqref{eq:increment-asymptotic}; the separate remainders
are $O(d^{-5})$ and do not affect the terms displayed.
The stronger strict concavity statement for every integer $d\ge2$
was already proved in Corollary~\ref{cor:discrete}.
\end{proof}

\section{A Gamma-law interpretation}\label{sec:gamma}
The real parameter $p$ is not merely an interpolation of dimensions.
It also measures the uniform distance between a Gamma characteristic
function and the characteristic function of a point mass at zero.
The scale can be fixed at one, since the frequency is unrestricted.

\begin{proposition}[Gamma distance]\label{prop:gamma}
For $\nu>0$, let
\[
 G(\nu)=\sup_{t\in\mathbb R}
             |1-(1-it)^{-\nu}|.
\]
The complex power is the branch continuous from $t=0$.
Then
\[
 G(\nu)=
 \begin{cases}
 1,&0<\nu\le1,\\
 C(\nu+1),&\nu>1.
 \end{cases}
\]
For $\nu\le1$ the supremum is approached only as $|t|\to\infty$.
For $\nu>1$, the maximizers are
$t=\pm\tan\theta_{\nu+1}$.
\end{proposition}
\begin{proof}
The Gamma integral \cite[\S5.9(i)]{DLMF} gives the characteristic
function $(1-it)^{-\nu}$. Set $\theta=\arctan|t|$ and $c=\cos\theta$.
The squared distance is
\[
 J_\nu(\theta)=1+c^{2\nu}-2c^\nu\cos(\nu\theta).
\]
For $0<\nu\le1$, concavity of $\log\cos$ gives
$\cos(\nu\theta)\ge c^\nu$.
Thus $J_\nu(\theta)\le1-c^{2\nu}<1$ at finite $t$,
and its limit as $|t|\to\infty$ is $1$.

Let $\nu>1$ and $p=\nu+1>2$. Direct differentiation gives
\[
 J_\nu'(\theta)
 =2\nu c^{p-2}
       [\sin(p\theta)-\sin\theta\,c^{p-1}].
\]
At any interior stationary point, expansion using the bracket's
vanishing yields
\[
 J_\nu(\theta)=[c^p-\cos(p\theta)]^2.
\]
At $\theta_p$ this value is $C(p)^2>1$, whereas the endpoint values
are $0$ and $1$. Every global maximum is therefore interior.
On the first lobe the square can reach $C(p)^2$ only at $\theta_p$.
On any later lobe, a negative value of $c^p-\cos(p\theta)$ has
modulus at most $1$, and a positive one is at most
$1+\cos^p(\pi/p)<C(p)$.
No other stationary point can be a global maximum.
\end{proof}

The identity is a one-dimensional Fourier-distance statement;
it does not assert that a noninteger number of random variables
has been introduced. It explains both the constant extension below
$p=2$ and the special role of the continuous profile.

\section{The real-valued comparison}\label{sec:real}
Complex phases yield constants approaching $2$. Restricting the
variables to real intervals produces a different, smaller limit.

\begin{proposition}[Real unit intervals]\label{prop:real}
For real random variables $|X_j|\le1$ and integers $d\ge2$,
\[
 \sup\left|\E\prod_jX_j-\prod_j\E X_j\right|
 =1+\left(1-\frac2d\right)^d.
\]
An extremizer is the sign vector with exactly one negative coordinate,
whose position is uniform on $\{1,\ldots,d\}$.
The constants tend to $1+e^{-2}$.
\end{proposition}
\begin{proof}
Conditionally on $(X_j)$, choose independent signs $S_j$ with
$\E(S_j\mid X_1,\ldots,X_d)=X_j$.
This preserves both the separate means and the joint product mean.
It suffices to consider signs.

Write $A=\E\prod_jS_j$, $B=\prod_j\E S_j$.
If $AB\ge0$, then $|A-B|\le1$. If $AB<0$, deterministic sign
changes make all means positive, hence $B>0>A$.
Let $N$ count the negative coordinates and put
$\pi_0=\Pr(N\text{ is even})<1/2$. Then
$A=2\pi_0-1$ and $\E N\ge1-\pi_0$.
The arithmetic--geometric mean inequality gives
\[
 B\le\left(1-\frac{2\E N}{d}\right)^d
 \le\left(1-\frac{2(1-\pi_0)}d\right)^d.
\]
The upper bound for $B-A$ is decreasing in $\pi_0$:
its derivative is
$2(1-2(1-\pi_0)/d)^{d-1}-2\le0$.
It is therefore at most $1+(1-2/d)^d$.
The stated one-negative-coordinate law attains this value.
The limit follows from $d\log(1-2/d)\to-2$.
\end{proof}

For $d\ge3$ this real constant is strictly below $C_d$.
Indeed, a real law attaining $C_d$ would satisfy
Theorem~\ref{thm:equality}, whose two phases have ratio
$e^{2i\theta_d}\notin\mathbb R$.
This contrasts a parity constraint for signs with the angle addition
available to complex phases.

\begin{theorem}[Exact real defect at prescribed coordinate means]
\label{thm:real-prescribed}
For $d\ge2$ and prescribed $m_i\in[-1,1]$, set
$q_i=(1-m_i)/2$ and $M=\prod_i m_i$. Choose
$b_i=\mathbf 1_{\{q_i>1/2\}}$ and put
\[
 a=\sum_i\min\{q_i,1-q_i\},\qquad
 \tau=\min_i|1-2q_i|,\qquad
 h_e=a+\tau\,\mathbf 1_{\{\sum_i b_i\not\equiv e\pmod2\}}
 \quad(e=0,1).
\]
Then the full attainable range of $\E\prod_i X_i$ over
$|X_i|\le1$ with $\E X_i=m_i$ is the interval
\begin{equation}\label{eq:real-prescribed-range}
 \boxed{\quad -1+2(1-h_0)_+
 \ \le\ \E\prod_iX_i\ \le\ 1-2(1-h_1)_+.\quad}
\end{equation}
Consequently the sharp absolute factorization defect at these means is
\begin{equation}\label{eq:real-prescribed-defect}
 \max\bigl\{|1-2(1-h_1)_+-M|,
             |-1+2(1-h_0)_+-M|\bigr\}.
\end{equation}
This is an exact reduction to the classical even/odd parity
polytope, not a priority claim concerning the polytope itself.
\end{theorem}
\begin{proof}
Conditionally independent randomized sign rounding, as in
Proposition~\ref{prop:real}, preserves every coordinate mean and the
expected product. It suffices to use signs $X_i=(-1)^{B_i}$ with
$\Pr(B_i=1)=q_i$.
We find the full interval $[L,U]$ of odd-parity probabilities by
adding one bit at a time.

Suppose the old parity bit has probability $r$ of being one and the
new bit has probability $q$. If their joint probability of two ones
is $z$, their table, in the order $(0,0),(0,1),(1,0),(1,1)$, is
\[
 (1-r-q+z,\ q-z,\ r-z,\ z).
\]
It is nonnegative exactly when
$\max(0,r+q-1)\le z\le\min(r,q)$.
The new odd-parity probability is $t=r+q-2z$, so for fixed $r$ its
range is $[|r-q|,\,1-|r+q-1|]$.
If $r$ ranges over $[L,U]$, the resulting interval has endpoints
\[
 L'=\max(0,L-q,q-U),\qquad
 U'=\min(1,U+q,2-L-q).
\]
Indeed the lower endpoint is the distance of $q$ from $[L,U]$,
and the upper endpoint is one minus the distance of $1-q$ from it.
All intermediate values occur: the feasible set of pairs $(r,z)$ is
convex and $t$ is linear.

These tables lift to actual laws of the full vector.
Choose an old law realizing $r$ and, conditional on its parity,
choose the new bit using the corresponding row of the table.
If a parity group has probability zero, its row is necessarily zero
and its conditional choice is immaterial.
Thus every old coordinate marginal is preserved, the new marginal
is $q$, and every feasible $t$ is realized. This also treats $r=0,1$.

For $e=0,1$, define the distance to the nearest binary vertex of parity $e$:
\[
 H_e(q_1,\ldots,q_d)=
 \min_{\substack{v\in\{0,1\}^d\\ \operatorname{parity}(v)=e}}
       \sum_i|q_i-v_i|.
\]
Appending a coordinate $q$ gives
\[
 H'_0=\min(H_0+q,H_1+1-q),\qquad
 H'_1=\min(H_1+q,H_0+1-q).
\]
For one bit, $H_0=q_1$, $H_1=1-q_1$ and $L=U=q_1$.
Substitution in the endpoint recursion proves inductively
\[
 L=(1-H_1)_+,\qquad U=\min(1,H_0).
\]
To evaluate $H_e$, round every $q_i$ to a nearest bit $b_i$.
The total cost is $a=\sum_i\min(q_i,1-q_i)$.
If the parity is wrong, changing one bit of smallest penalty
$|1-2q_i|$ costs an additional $\tau$; changing any odd number of bits
cannot have a smaller additional cost. Thus $H_e=h_e$ as defined in the theorem.
Ties at $q_i=1/2$ cause no ambiguity because then $\tau=0$.
Finally $\E\prod_iX_i=1-2t$ gives
\eqref{eq:real-prescribed-range}. Subtracting the fixed $M$ and
taking the more distant endpoint proves
\eqref{eq:real-prescribed-defect}.
\end{proof}

\paragraph{The full parity-polytope interpretation is retained.}
Let $\mathcal P_e$ be the convex hull of binary vertices of parity $e$.
The interval just proved shows, without an additional vertex theorem,
\[
 \mathcal P_e=\{q\in[0,1]^d:H_{1-e}(q)\ge1\}.
\]
Equivalently, $\|q-v\|_1\ge1$ for every vertex $v$ of the opposite
parity, the classical parity-polytope inequalities
\cite{Jeroslow1975}. The stronger metric statement is also preserved:
\[
 d_1(q,\mathcal P_0)=(1-H_1(q))_+,\qquad
 d_1(q,\mathcal P_1)=(1-H_0(q))_+.
\]
For example, replacing each odd outcome by the even vector obtained
by flipping its first bit moves the mean by at most its odd mass,
so $d_1(q,\mathcal P_0)\le L$.
Conversely, from an even law with mean $q'\in\mathcal P_0$, change
bit $i$ only in the required direction, with total probability
$|q_i-q'_i|$. The old marginal supplies this change because both
probabilities lie in $[0,1]$. A union bound makes the resulting odd
mass at most $\|q-q'\|_1$. Taking a nearest $q'$ gives the reverse
inequality. Interchanging parity gives the second formula.
Thus the elementary recursion does not discard either the global
polytope description or the distance-to-parity conclusion.

\paragraph{Interpretation.}
Unlike the complex prescribed-mean profile, the real problem is
controlled by a binary parity constraint. Its exact answer uses only
individual distances of the given means from fair signs and one
smallest parity correction, not a search over joint laws.
The parity-polytope geometry and its inequalities are classical
\cite{Jeroslow1975}; the related Fr\'echet-class geometry of Bernoulli
laws with prescribed margins has been studied by Fontana and Semeraro
\cite{FontanaSemeraro2018}. What is recorded here is the direct
probabilistic application to this particular factorization defect.

For example, take $m_i=1-2/d$ ($d\ge3$), so $q_i=1/d$.
The interval in \eqref{eq:real-prescribed-range} contains the endpoint
$-1$, attained by a uniformly placed single minus sign, and hence the
centered defect reaches $1+(1-2/d)^d$. Thus the familiar universal
real extremizer is recovered from the fixed-mean parity geometry,
rather than introduced as an unrelated special construction.

\section{Scope and conclusions}\label{sec:scope}
The prescribed-mean theorem is the organizing result.
It separates a geometric bound from the coupling that attains it;
the universal optimization then forces equal angles and a common sign.
The same stationary equation explains the analytic curve, its unique
inflection, the strict discrete concavity of $C_d$, and the Gamma distance.

The classification of equality concerns the random phases at a fixed
frequency. For an arbitrary law, a frequency supremum need not be attained.
The theorem does not classify all laws having a sequence of nearly
extremizing frequencies, nor does it provide a general stability modulus
for nearly optimal distributions.

Prescribing the complete marginal distributions is also a different
problem. The mean-modulus construction here need not be feasible under
those additional constraints. Likewise, the sharp population bound does
not supply a finite-sample calibration for the unrestricted empirical
supremum.

These distinctions leave concrete further questions: quantitative
stability of the common-sign geometry, exact feasible profiles for
specified marginal laws, and sharp analogues for other phase alphabets.
None of these extensions is used in the proofs above.
The results on rational parameters in the following appendix record a
short algebraic consequence of the stationary equation; the general
factorization and Galois theory of the resulting polynomials lie beyond
the present article.

\appendix
\section{Rational parameters}\label{app:rational}
\begin{proposition}\label{prop:rational}
Let $p=r/s>2$ be rational in lowest terms. Put
$\phi=\theta_p/s$ and $x=\cos\phi$. Then
\[
 U_{r-1}(x)^s-U_{s-1}(x)^sT_s(x)^{r-s}=0
\]
and
\[
 C(p)=T_s(x)\frac{U_{r-1}(x)}{U_{s-1}(x)}-T_r(x).
\]
In particular, $C(p)$ is algebraic.
Moreover, $\theta_p$ and $C'(p)$ are transcendental.
\end{proposition}
\begin{proof}
Using the trigonometric formulas for $T_n,U_n$, stationarity becomes
\[
 U_{r-1}(x)=U_{s-1}(x)T_s(x)^{(r-s)/s}.
\]
Here $T_s(x)=\cos\theta_p>0$ and
$U_{s-1}(x)=\sin\theta_p/\sin\phi\ne0$.
Raising to the $s$th power gives the polynomial.
It is not identically zero: at $x=1$ its value is $r^s-s^s\ne0$.
Thus $x$, $\cos\theta_p$ and $C(p)$ are algebraic,
and the displayed formula follows by substituting stationarity.

Since $e^{i\theta_p}$ is algebraic and $\theta_p\ne0$,
the Hermite--Lindemann theorem makes $\theta_p$ transcendental.
For the derivative, let $c=\cos\theta_p$ and $T=\tan\theta_p$.
Then $c,T,c^p$ are nonzero algebraic numbers, and
\[
 \frac{C'(p)}{c^p}
 =\frac{T}{2i}\operatorname{Log}(e^{2i\theta_p})+\log c.
\]
The principal logarithm equals $2i\theta_p$, since $0<2\theta_p<\pi$.
This is a nonzero algebraic linear combination of logarithms of
nonzero algebraic numbers, its nonvanishing following from $C'(p)>0$.
Baker's theorem says that such a nonzero combination is transcendental
\cite[Chapters~1--2]{Baker1975}.
Multiplication by the nonzero algebraic $c^p$ proves the claim.
\end{proof}

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}